\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,needspace}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,52,83}
\definecolor{accent}{RGB}{0,117,110}
\definecolor{greyline}{RGB}{150,158,168}
\newcommand{\runningtitle}{Attainment in finite Lipschitz extension problems}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Attainment in Finite Lipschitz Extension Problems and Intersections of Three Balls},
  pdfkeywords={Lipschitz extension, Chebyshev centers, Helly numbers, analytic sets, dual spaces}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\hh}{\overline h}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\BB}{\mathcal N}
\newcommand{\ellp}{\ell_2^2}
\newcommand{\cA}{\mathcal A}
\begin{document}
\title{Attainment in Finite Lipschitz Extension Problems\\[2pt] and Intersections of Three Balls}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
For a finite graph with prescribed values in a Banach space, one can ask for the infimum of the Lipschitz constants of all extensions, or ask whether an extension exists at a specified bound. We prove that the size of the boundary tests needed to recover the infimum for every input depends only on the linear isometry class of the dual. Within one such class we construct spaces isomorphic to $c_0$ for which the first failure of attainment occurs at any prescribed number $r$ of free vertices, with $r=\infty$ denoting universal attainment. For at most $q$ free vertices, the sharp test size for the infimum in this family is $2q+2$. For exact feasibility the sharp size is $2q+2$ below $r$ and infinite from $r$ on. At each finite threshold we vary one boundary value affinely over a separable Banach space. For a fixed linear part and variable translation, the feasible sets contained in the unit ball are precisely its analytic subsets closed under probability barycenters.
\end{abstract}


\section{Three centers and two testing problems}\label{s:intro}

Suppose that three points in a Banach space are pairwise at distance two. Suppose also that balls of radius $1+\delta$ about them intersect for every $\delta>0$. Is there a point within distance one of all three? In finite dimensions compactness gives an affirmative answer. In one space constructed here, even if two centers stay fixed and the third runs around a Euclidean circle, the set of angles with an affirmative answer can be any analytic set. Only the translation of the circle needs to change.

The three centers are boundary values on the leaves of a star. Its central vertex is the one unknown. More generally, one can ask how many unknowns are needed before an optimal extension can fail to exist, and what information about this number survives passage to the dual space.

\subsection{Conventions and main results}

All Banach spaces are real, and all balls are closed unless specified otherwise. Write $B_E$ for the closed unit ball of a Banach space $E$. Let $H=(V,D)$ be a finite simple graph with positive edge lengths $l_e$. For a boundary $B\subseteq V$ and $f:B\to Y$, put
\begin{equation}\label{eq:stretch}
 \operatorname{Lip}_H F=\max_{uv\in D}\frac{\|F(u)-F(v)\|}{l_{uv}},
 \qquad L_Y(f)=\inf_{F:V\to Y,\ F|_B=f}\operatorname{Lip}_H F .
\end{equation}
An empty maximum is zero. On a connected graph the first quantity is the Lipschitz constant for the shortest-path metric. We say that $f$ is feasible at bound $b$ if an extension $F$ has $\operatorname{Lip}_H F\le b$.

A test on $S\subseteq B$ releases the values on $B\setminus S$ and retains \emph{every vertex and edge}. The free vertices of the original problem are those in $V\setminus B$. A test may have additional unknowns, but the parameter $q$ counts only the original free vertices. For a nonzero target $Y$ and a positive integer $q$ define the following invariants, using $\infty$ when there is no finite minimum.
\begin{itemize}[leftmargin=1.6em]
\item The \emph{infimal testing number} $\hh_Y(q)$ is the least nonnegative integer $h$ such that, whenever $|V\setminus B|\le q$,
\begin{equation}\label{eq:test}
 L_Y(f)=\max_{S\subseteq B,\ |S|\le h} L_Y(f|_S).
\end{equation}
\item The \emph{exact testing number} $h_Y(q)$ is the least $h$ such that, under the same size bound, feasibility at one for each $f|_S$ with $|S|\le h$ implies feasibility at one for $f$.
\item The \emph{first nonattainment index} $a_Y$ is the minimum number of free vertices in a problem in which no extension attains $L_Y(f)$.
\end{itemize}
Each test can use its own extension. Scaling and testing at every positive bound strictly above the right side of \eqref{eq:test} give $\hh_Y(q)\le h_Y(q)$. When $q<a_Y$ equality holds. If $\hh_Y(q)=\infty$ this follows immediately. Otherwise suppose every test on at most $\hh_Y(q)$ values passes at one. Equation~\eqref{eq:test} gives $L_Y(f)\le1$. Only the original problem needs to attain its infimum.

\begin{theorem}[Prescribed first failure]\label{th:main}
Let
\[
 I_3=\{1,2,3,\ldots\}\cup\{\infty\},\qquad I_2=I_3\setminus\{2\}.
\]
For each $d\in\{2,3\}$ there is a family $(Y_r)_{r\in I_d}$ of Banach spaces isomorphic to $c_0$ with pairwise linearly isometric duals such that, for every $q\ge1$,
\begin{equation}\label{eq:main}
 a_{Y_r}=r,\qquad \hh_{Y_r}(q)=(d-1)q+2,\qquad
 h_{Y_r}(q)=
 \begin{cases}
 (d-1)q+2 & q<r,\\
 \infty & q\ge r .
 \end{cases}
\end{equation}
The isometries of the duals are asserted within each family.
\end{theorem}

For example, take $d=3$. For $Y_2$ and $Y_\infty$ the sharp test size for the infimum with two free vertices is six. In $Y_\infty$ six values also suffice for exact feasibility. In $Y_2$ the exact number jumps from four for one free vertex to infinity for two. Thus tests on subsets of bounded size can determine the optimal value even when no uniform bound on the subset size suffices to certify feasibility. The construction for $d=2$ makes no assertion for $r=2$.

For the descriptive results, an \emph{analytic} set is a continuous image of a Polish space, with the empty set allowed. A subset $C\subseteq B_E$ is \emph{closed under barycenters} if $\int x\,d\nu(x)\in C$ for every Borel probability on $E$ concentrated on $C$. Concentration is understood in the completion of the measure. All vector integrals are Bochner integrals.

\begin{theorem}[One moving boundary value]\label{th:aff}
For each finite $r\in I_d$ the space $Y_r$ of Theorem~\ref{th:main} admits a fixed connected graph with $r$ free vertices, fixed lengths and fixed boundary values except at one leaf. Write $\cA_r\subseteq Y_r$ for the values of this leaf that give feasibility at one. For each separable Banach space $E$ there is a bounded linear injection $J_E:E\to Y_r$ such that, for $C\subseteq B_E$, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $C$ is analytic and closed under barycenters.
\item Some $y_C\in Y_r$ satisfies
\begin{equation}\label{eq:slice}
 C=\{x\in E:y_C+J_E x\in\cA_r\}.
\end{equation}
\end{enumerate}
For each $E$ the injection is fixed before $C$ is chosen. The translations can be chosen in a common compact set. For these choices and every $x\in B_E$, all boundary distances equal graph distances and every test retaining at least two boundary values has infimum one. The injection can be compact. For $E=c_0$ or the Euclidean plane $\ellp$ one may instead take a linear isometry.
\end{theorem}

\begin{corollary}[A translated circle]\label{cor:circle}
In $Y_1$ there are two points $b_+,b_-$ and a linear isometry $J:\ellp\to Y_1$ with the following property. For every analytic $D_0\subseteq S^1$ a translation $y$ makes the three unit balls with centers
\[
                  b_+,\quad b_-,\quad y+Jx
\]
intersect exactly for $x\in D_0$ as $x$ ranges over $S^1$. At every angle all three pairwise distances are two and the infimal enclosing radius is one.
\end{corollary}

We also realize intersections of closed convex sets on fixed graphs (Theorem~\ref{th:many}). For one target, the graphs induced by the free vertices on which attainment is guaranteed for all boundary data are exactly the forests (Theorem~\ref{th:forest}).

\subsection{The case of one free vertex and earlier work}

For a single free vertex with unknown value $z$, let $y_i$ be the values at its neighbors and $l_i$ the incident edge lengths. The part of the optimization involving $z$ is
\[
                \inf_{z\in Y}\ \max_i l_i^{-1}\|z-y_i\| .
\]
The other edges supply a fixed lower bound. This observation puts all three invariants in the setting of classical problems on balls.

\lead{Existence of centers}
The condition $a_Y>1$ is precisely membership in Vesel\'y's class $(\mathrm{GC})$ \cite[Theorem 2.7 and Definition 2.8]{ves97}. Indeed, $(\mathrm{GC})$ gives a weighted Chebyshev center for every finite tuple with positive weights, hence a minimizer of the displayed expression. Conversely, any such tuple and weights occur on a star with reciprocal edge lengths. Thus $Y_2$ in the $d=3$ family of Theorem~\ref{th:main} has all these centers, yet even an edge joining two free vertices can prevent attainment. Vesel\'y \cite{ves01,ves02} also studied triangles without Chebyshev centers under renorming and existence of centers in hyperplanes of $c_0$.

\lead{Intersection tests}
For $n>k\ge2$ the $n.k.$ intersection property says that $n$ balls intersect whenever every $k$ of them intersect. Its almost version asks for an intersection after adding any $\delta>0$ to all radii \cite{lima,lr}. In this terminology,
\begin{align*}
  h_Y(1)\le k &\quad\Longleftrightarrow\quad
        Y\text{ has the }n.k.\text{ intersection property for all }n>k,\\
  \hh_Y(1)\le k &\quad\Longleftrightarrow\quad
        Y\text{ has its almost version for all }n>k .
\end{align*}
For the forward implication take a star with edge lengths equal to the radii. Released leaves can be put at the center. Conversely, in a one-vertex problem the tests give intersections for all $k$-subfamilies at the free vertex and verify the remaining edges by pairs. A zero radius causes no difficulty since pairwise intersection then gives a common point.

For the second equivalence, if all $k$-tuples intersect then the infimal tests on the star give a full infimum at most one. An extension at stretch $1+\varepsilon$, with $\varepsilon\max_i l_i\le\delta$, gives the enlarged intersection. Conversely, take $b$ strictly above the maximum of the test infima. Every $k$ of the balls of radii $b l_i$ at the neighbors meet. The almost property supplies a common point after enlargement by $\delta$, giving stretch at most $b+\delta/\min_i l_i$. Let $\delta$ decrease to zero and then decrease $b$ to the test maximum. When there are at most $k$ neighbors, their values can be tested together. An isolated free vertex imposes no conditions.

\lead{Several free vertices}
For multiple unknowns the weighted maximum of distances is related to multifacility minimax location, for which conjugate duality is well developed \cite{ww}. The finiteness principle for Lipschitz selections \cite{fs} concerns sets of bounded affine dimension and allows a factor in the Lipschitz bound. Here the tests retain the whole graph and must preserve the bound exactly. We will use a sequence space with a prescribed dual decomposition. Related constructions with scalar sequences occur in the study of hyperplanes of $c$ with dual isometric to $\ell_1$ \cite{cmp}.

\lead{Plan of proof}
Section~\ref{s:dual} separates the dual description of the infimum from the existence of a minimizer. Sections~\ref{s:model}--\ref{s:assemble} couple finite-dimensional problems by convergence conditions. A small perturbation in infinitely many coordinates enforces a scalar inequality. Ranks of edge constraints determine how many free vertices are needed to produce it. Section~\ref{s:aff} proves the affine classification and explains how the circle example alone also follows from Kaufman's renorming theorem \cite{kauf}. Section~\ref{s:forest} treats the role of cycles.

\section{What the dual determines}\label{s:dual}

\begin{proposition}\label{prop:dual}
For a fixed finite graph, boundary, edge lengths and family of tests, the assertion that the tests recover the infimum for every boundary map depends only on the linear isometry class of $Y^*$. In particular, linearly isometric duals give identical infimal testing numbers.
\end{proposition}
\begin{proof}
Orient each edge and let $\partial F$ denote the list of tail values minus head values. Put the norm $\max_e\|z_e\|/l_e$ on $Y^D$. For any extension $F_0$ the infimum in \eqref{eq:stretch} is the distance from $\partial F_0$ to the space of $\partial U$ with $U|_B=0$. By Hahn--Banach,
\begin{equation}\label{eq:flows}
 L_Y(f)=\sup_{\xi\in K}\sum_{b\in B}\xi_b(f(b)),\quad
 K=\left\{(\operatorname{div}\psi)|_B:
 \begin{array}{l}
 \psi\in(Y^*)^D,\ \sum_e l_e\|\psi_e\|\le1,\\
 \operatorname{div}\psi=0\ \text{on }V\setminus B
 \end{array}\right\}.
\end{equation}
Here divergence is outgoing sum minus incoming sum. Indeed, summation by vertices gives exactly the condition for annihilating all the allowed displacements. Releasing $B\setminus S$ replaces $K$ by $K_S=\{\xi\in K:\supp\xi\subseteq S\}$.

The flow ball is weak-star compact and the divergence equations are weak-star closed. Thus $K$ and each $K_S$ are weak-star compact and convex. For a nonempty test family $\mathcal S$, the convex hull of $\bigcup_{S\in\mathcal S}K_S$ is compact in this topology too, as the continuous image of the product of the $K_S$ and a finite simplex. By separation, equality of the support functions for every $f$ is equivalent to
\[
                         K=\conv\bigcup_{S\in\mathcal S}K_S .
\]
Equivalently, every extreme point of $K$ has support contained in some $S\in\mathcal S$. Indeed, a finite convex representation of an extreme point uses only that point with positive weight. In the other direction, the convex hull on the right is weak-star closed, so the Krein--Milman theorem applies. For the unit star, $K$ is the unit ball of the zero-sum subspace of $\ell_1(B,Y^*)$. Testing all sets of size at most $k$ then recovers the support criterion of Lima \cite{lima,lr}.

The convex hull identity is preserved by applying any surjective linear isometry of duals coordinatewise. No weak-star continuity of that isometry is required. An empty test family with maximum zero can be replaced by the single test on the empty set.
\end{proof}

\lead{Passing to the bidual}
Let $\iota:Y\to Y^{**}$ be the canonical isometry. For a given boundary map,
\begin{equation}\label{eq:bidual}
                 L_Y(f)=\min_{G|_B=\iota f}\operatorname{Lip}_H G,
                 \qquad G:V\to Y^{**}.
\end{equation}
In fact every admissible flow in \eqref{eq:flows} can be paired with the edge differences of $G$. Its boundary pairing is at most $\operatorname{Lip}_H G$, so the right side is bounded below by $L_Y(f)$. For the reverse bound, embed a minimizing sequence into $Y^{**}$ and use zero on components disjoint from $B$. Paths to the boundary give a common bound on all values. A weak-star convergent subnet exists by compactness, and weak-star lower semicontinuity of the norm gives a minimizer. Thus $q<a_Y$ means precisely that every bound achievable in $Y^{**}$ for such data with at most $q$ free vertices is achievable in $Y$.

\begin{lemma}[Sharp finite-dimensional bound]\label{lem:helly}
In dimension $d\ge2$ every infimum is attained and $\hh_Y(q)\le(d-1)q+2$. For $Y=\ell_2^d$ equality holds even when the graph on the free vertices is a tree.
\end{lemma}
\begin{proof}
On a component meeting the boundary, paths to a prescribed vertex bound the values of any minimizing sequence. On all other components use zero. Finite-dimensional compactness gives a minimizer.

If the infimum is zero, so are all the test infima. Otherwise fix a nonnegative bound below the infimum. Take a minimal infeasible family of edge inequalities at this bound. A boundary-to-boundary inequality alone uses two values. Otherwise the $k$ involved free vertices form a connected graph through the chosen internal edges, since disconnected groups of variables could be solved independently. There are at least $k-1$ internal edges. Helly's theorem \cite{helly} in dimension $dk$ bounds the family by $dk+1$ inequalities. At most $(d-1)k+2$ boundary values occur, and retaining them preserves the obstruction. The maximum over the finitely many tests of this size or smaller is at least the chosen bound. Letting the bound increase to the infimum proves the estimate.

For sharpness, take a unit-edge tree with $q$ internal vertices of degree $d+1$ and all leaves prescribed. Start with a star and repeatedly give a leaf $d$ new children. There are $(d-1)q+2$ leaves. Color the edges properly with $d+1$ colors by working outwards. Orient edges from black to white in a bipartition. For the centered regular simplex of unit vectors $v_1,\ldots,v_{d+1}$ in $\R^d$, prescribe an assignment $F$ by
\[
 F(b)-F(w)=v_i \qquad\text{on each edge }e=bw\text{ of color }i .
\]
The tree makes these equations consistent. If a displacement $U$ vanishes at all leaves, the rows
$R_e(U)=\langle v_i,U(b)-U(w)\rangle$ sum to zero by balance at each internal vertex. In particular, strict improvement would make every row negative, since $\|v_i+h\|_2<1$ implies $2\langle v_i,h\rangle<-\|h\|_2^2$.

After releasing one leaf these rows are independent. In a dependence the coefficient at its incident edge must vanish. At each internal vertex all incident coefficients are equal, since the only relation among the simplex vectors is their sum, up to scaling. Hence all coefficients vanish. Solve $R_e(U)=-1$ simultaneously. For small $\tau>0$ each squared edge length becomes $1-2\tau+O(\tau^2)<1$ at $F+\tau U$. Every proper test therefore has strictly smaller infimum.
\end{proof}

\section{Coupled sequences of finite-dimensional spaces}\label{s:model}

On $\R^p$ take norms $\|\cdot\|_n$ converging uniformly on the Euclidean unit ball to a norm $\|\cdot\|_0$. Denote the spaces by $E_n$ and $E_0$. Write $c(E_0)$ for the space of convergent sequences in $E_0$, with the supremum norm. For each $n\ge1$ fix finitely supported probability weights $(w_{nj})_{j\ge1}$ and set $T_n x=\sum_jw_{nj}x_j$. Define
\begin{align}
 W&=\{(x,z):x\in c(E_0),\ z_n\in E_n,\ \|z_n-T_nx\|_n\to0\},\label{eq:W}\\
 \|(x,z)\|&=\max\{\sup_j\|x_j\|_0,\ \sup_n\|z_n\|_n\}.\notag
\end{align}
Write $Tx=(T_nx)_{n\ge1}$. The principal coordinates $x_j$ include the limit $x_\infty$ by convention. We call $z_n$ the auxiliary coordinates. Uniform equivalence of the norms and the change of variables $(x,z)\mapsto(x,z-Tx)$ show that $W$ is a Banach space isomorphic to $c_0$, since $c(E_0)$ splits into its limit and a null sequence.

\begin{lemma}\label{lem:W}
The coordinate evaluations identify $W^*$ isometrically with
\[
 \left(\bigoplus_{j\in\N\cup\{\infty\}} E_0^*\right)_{\ell_1}
 \oplus_1\left(\bigoplus_{n\ge1} E_n^*\right)_{\ell_1},
 \qquad \N=\{1,2,\ldots\}.
\]
For any finite graph and boundary map into $W$,
\begin{equation}\label{eq:sup}
                    L_W(f)=\sup_{\pi} L_{\operatorname{ran}\pi}(\pi f),
\end{equation}
where $\pi$ runs through all principal and auxiliary coordinate maps with their indicated norms.
\end{lemma}
\begin{proof}
Restrict a functional to $x=0$, a $c_0$-sum of the $E_n$. Subtract its summable auxiliary evaluations. The remainder factors continuously through $c(E_0)$ via the bounded section $x\mapsto(x,Tx)$. Splitting off the limit gives the stated unique representation. The sum of the norms bounds the functional norm from above. For finitely many evaluations choose unit vectors giving each of their norms separately, including the limit if present. Use zero as the limit if it is unspecified. Take $x$ eventually constant at the chosen limit and set $z_n=T_nx$ beyond an arbitrarily large cutoff, using zero at unspecified earlier auxiliary positions. This gives
\[
     \sup_{n>N}\|T_nx\|_n
      \le \sup_{n>N}\sup_{\|v\|_0\le1}\|v\|_n=1+o(1)
      \quad(N\to\infty),
\]
so the norm of the whole pair is at most $1+o(1)$. This proves the reverse bound for finite sums and hence by approximation for all sums.

Write $b$ for the right side of \eqref{eq:sup}. Contractivity gives the lower bound. Given $\delta>0$, solve the limit problem at $b$ and copy its free values on the principal tail, using the actual boundary there. All sufficiently late principal coordinates then have stretch at most $b+\delta$. Solve the finitely many earlier problems at $b$. On the auxiliary tail use $T_n$ of these principal assignments at free vertices. The stretch of their averages in $E_0$ is at most $b+\delta$. The change of norm and the errors $z_n-T_nx$ at the finitely many boundary vertices increase it by $o(1)$, since the graph is finite and lengths are positive. Solve any exceptional auxiliary coordinates separately. The assignments lie in $W$ and have stretch at most $b+2\delta$. Let $\delta$ decrease to zero.
\end{proof}

For attainment we use a uniform version of the error bound for linear inequalities \cite{hoff}. Assume now that $\|u\|_n=\max_{\lambda\in\Lambda}|\phi_{\lambda,n}(u)|$ with $\Lambda$ finite and $\phi_{\lambda,n}\to\phi_{\lambda,0}$. On a graph with $k$ free vertices the signed edge inequalities have rows on $(\R^p)^k$ of the forms
\begin{equation}\label{eq:rows}
 \pm\phi_{\lambda,n}(U_i),\qquad
 \pm\phi_{\lambda,n}(U_i-U_j).
\end{equation}
Edges between prescribed vertices impose only scalar checks. We say that the rows are \emph{stable} if every fixed subfamily independent for infinitely many $n$ is independent at $n=0$.

\begin{lemma}[Attainment by stable rows]\label{lem:error}
If the rows are stable for a graph with a given boundary, every problem on it with target $W$ attains its infimum.
\end{lemma}
\begin{proof}
Write $A_n$ for the row matrices. If there are no variable rows, the assertion is immediate. For any nonempty $P_n=\{u:A_nu\le b_n\}$ there is a bound, uniform in $n$ and $b_n$,
\begin{equation}\label{eq:hoff}
 \dist_2(u,P_n)\le C\|(A_nu-b_n)_+\|_\infty .
\end{equation}
Indeed, for the Euclidean nearest point $v$ to $u\notin P_n$, the vector $u-v$ is in the closed, finitely generated cone of active normals. Otherwise a separating direction would move $v$ toward $u$ while preserving all inequalities for a short distance. Eliminate dependencies in a nonnegative representation by subtracting a multiple of a relation until a coefficient vanishes. This gives $u-v=A_{n,I}^*\lambda$ for independent active rows and $\lambda\ge0$. The least singular values $\min_{\|\lambda\|_2=1}\|A_{n,I}^*\lambda\|_2$ of all such full-row-rank matrices have a common positive lower bound $\gamma$. Otherwise, by finiteness of the possible $I$, one such family would lose rank at the limit. Hence
\[
 \|u-v\|_2^2
 =\langle\lambda,A_{n,I}u-b_{n,I}\rangle
 \le \sqrt{|I|}\,\gamma^{-1}\|u-v\|_2\,\|(A_nu-b_n)_+\|_\infty .
\]
This proves \eqref{eq:hoff}, including the fixed matrix at $n=0$.

Use the bound $b=L_W(f)$ in each coordinate. All coordinate systems are feasible by Lemmas~\ref{lem:helly} and~\ref{lem:W} (in dimension one the same compactness proof applies). At the principal coordinates, the free values from a limit solution violate the inequalities by $o(1)$. Correct them by $o(1)$ using \eqref{eq:hoff} at $n=0$. Their averages $T_n$ now violate the auxiliary inequalities by $o(1)$, since the boundary errors tend to zero and the norms converge. Correct once more by \eqref{eq:hoff}. The corrected free values satisfy \eqref{eq:W} and have stretch at most $b$.
\end{proof}

\section{A constraint that first appears at a prescribed size}\label{s:blocks}

We now construct a finite system that imposes one scalar inequality by an arbitrarily small change of norm and boundary data. Here and below, a \emph{variable leaf} is a prescribed boundary vertex whose value depends on a parameter. It is never among the $r$ free vertices of the original problem. We may use any positive finite number of copies. Each copy has its own parameter and the same neighbor, vertex $1$.

\begin{lemma}\label{lem:block}
For a positive integer $r$ put $p=3$ if $r=2$ and $p=2$ otherwise. There exist a connected graph with $r$ free vertices and boundary leaves, a reference assignment $P\in(\R^p)^r$, a vector $V\in(\R^p)^r$, a functional $\ell$ with $\ell(V_1)=1$, and constants $\eta,\epsilon_0>0$ with the following properties.

The norms on $\R^p$ are maxima of absolute values of finitely many labeled forms, depending on $0\le\epsilon<\epsilon_0$ and $\sigma\in\{-1,1\}$. For each label the form has the same limit for both signs at $\epsilon=0$. Fixed leaves and variable leaves with thresholds $|\beta|\le\eta$ have values within $O(\epsilon)$ of their respective limits, independent at the limit of $\sigma,\beta$. Each variable value depends affinely on $\beta$ with nonzero linear coefficient of norm $O(\epsilon)$ for $\epsilon>0$. Its edge has length one.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item At $\epsilon=0$ every assignment feasible at one has the form $P+tV$, and every $|t|\le\eta$ works.
\item At $\epsilon>0$ feasibility of $Z$ at one implies, for every variable leaf,
\begin{equation}\label{eq:signal}
                \sigma\ell(Z_1-P_1)\le\beta .
\end{equation}
This implication holds for all real thresholds. Conversely, for thresholds in $[-\eta,\eta]$, if $|t|\le\eta$ and $\sigma t\le\beta$ for all copies, $P+tV+R$ works with $R=O(\epsilon)$ independent of $t$.
\item For any sequence $\epsilon_n\to0$ of positive parameters and any signs, every graph with fewer than $r$ free vertices has stable rows.
\end{enumerate}
In (a) and (b) we prescribe all fixed leaves and at least one variable leaf. All estimates are uniform in the number of copies.
\end{lemma}

\subsection{One free vertex}

Use a star with unit edges. In coordinates $(a,t)$ put $D=1-\epsilon/4$, $\epsilon_0=1/2$, $\eta=1/16$, and use
\[
 \|(a,t)\|_{\epsilon,\sigma}=\max\{|a|,|t|,|Da+\epsilon\sigma t|\}.
\]
The two fixed values and the variable value are respectively
\[
 \left(-1+\frac{\epsilon}{4D},\ \pm\frac12\right),
 \qquad \left(1-\frac{\epsilon\beta}{D},0\right).
\]
At the limit the solution set is $a=0,\ |t|\le1/2$. Take $P=0$, $V=(0,1)$ and $\ell(a,t)=t$. On the two fixed edges the third form on the free point minus the leaf takes the values $1+Da+\epsilon\sigma t$ and $1-\epsilon+Da+\epsilon\sigma t$. Hence $Da+\epsilon\sigma t\le0$. A variable edge forces $Da\ge-\epsilon\beta$ by its first coordinate. These give \eqref{eq:signal}.

Set $b=\min\beta$ over the copies. For the converse take $a=-\epsilon b/D$. On the fixed edges the first difference is $1-\epsilon(b+1/4)/D$ and the third form ranges between $1-\epsilon(1/2+2\eta)$ and $1$ when $\sigma t\le b$. On a variable edge the same two quantities are
\[
 -1+\epsilon(\beta-b)/D,\qquad -1+\epsilon(1/4+\beta-b+\sigma t).
\]
Both belong to $[-1,1]$, as do the second differences. The correction is $(a,0)$. Stability for zero free vertices is automatic.

\subsection{A perturbation shared by the remaining cases}\label{ss:perturb}

In the next two constructions, the inequalities active at $P$ have linear parts $R_e(U)\le0$ in the displacement $U=Z-P$. Here $e$ counts active inequalities, allowing two on one edge. We verify that these rows have a positive dependence $\sum c_eR_e=0$, $c_e>0$, and common kernel $\R V$ with $V_1\ne0$. All feasible displacements must then lie in that kernel. Strict slack of the other inequalities gives a segment $|t|\le\eta$.

One designated leaf has value $P_1-h$ and unique active form $\phi$, with $\phi(h)=1$. This label is inactive on every other edge at $P$ before copying. Choose $\ell(V_1)=1$. Replace the form throughout the norm and the leaf value at each copy by
\begin{equation}\label{eq:perturb}
 \phi'=\phi+\epsilon\sigma\ell,\qquad
 P_1-\frac{1-\epsilon\beta}{\phi'(h)}h .
\end{equation}
The denominator stays positive for small $\epsilon$. The designated inequality becomes
\[
              \phi(U_1)+\epsilon\sigma\ell(U_1)\le\epsilon\beta .
\]
Add the other active inequalities using the positive dependence, keeping just one copy at a time. Division by the positive multiplier times $\epsilon$ gives \eqref{eq:signal} for every real $\beta$. For the converse put $U=tV$. The displayed inequality reduces to $\sigma t\le\beta$, while all unchanged active inequalities hold at equality. A finite list of strict inequalities at $P$ remains strict after reducing $\eta$ and $\epsilon_0$, uniformly for both signs and $|t|,|\beta|\le\eta$. Repeated copies use the same list. Thus $R=0$ works. The forms still span the dual for small $\epsilon$.

\subsection{Two free vertices}

In $\R^3$ write $\alpha=1/3$ and take the maximum of the absolute values of
\[
 J_\pm=a\pm(b+c),\qquad A_\pm=\alpha a\pm b,\qquad B_\pm=\alpha a\pm c .
\]
Use a unit edge with reference values $P_1=0$ and $P_2=(1,0,0)$. Attach unit leaf edges with signed forms $A_+,A_-$ at vertex $1$ and $-B_+,-B_-$ at vertex $2$. The leaf of type $\psi$ at $i$ has value $P_i-h_\psi$, where
\[
 h_{A_\pm}=(3/10,\ \pm9/10,\ \mp9/20),\quad
 h_{B_\pm}=(3/10,\ \mp9/20,\ \pm9/10),\quad h_{-\psi}=-h_\psi .
\]
Substitution gives $\psi(h_\psi)=1$, with all other labels strictly below one in absolute value. The internal edge has just $J_\pm$ active on $P_2-P_1$. The required positive relation is
\[
 (A_++A_-)(U_1)-(B_++B_-)(U_2)+
          \alpha(J_++J_-)(U_2-U_1)=0 .
\]
The four leaf equations give $U_1=(0,0,t)$, $U_2=(0,s,0)$ and the internal ones force $s=t$. Use $\phi=A_+$ and $\ell(a,b,c)=c$ in \eqref{eq:perturb}.

On a graph with one free vertex, independent rows use at most three distinct labels. Every triple of distinct limiting labels is independent. A same-type pair spans the first coordinate functional and its own transverse form, with the third label outside this span. For one of each type the absolute determinant is $|1\pm\alpha\pm\alpha|>0$. This proves stability.

\subsection{A cycle of arbitrary length}\label{ss:cycle}

Let $r\ge3$ and use cyclic indices. Identify planar vectors with forms by the Euclidean inner product. We seek unit directions $n_i,a_i$ and positive weights $\lambda_i,\mu_i$ satisfying
\begin{equation}\label{eq:balance}
               \lambda_i n_i-\lambda_{i-1}n_{i-1}+\mu_i a_i=0 .
\end{equation}
To ensure stability on smaller graphs we choose the directions so that any $2r-1$ of their $2r$ slopes are algebraically independent over $\mathbb Q$.

\lead{Choosing the directions}
Start near the oriented unit edge directions of a regular $r$-gon, rotated so that neither those directions nor consecutive differences are vertical. Choose vectors $u_i=(s_i,s_ix_i)$ in this neighborhood with the $2r$ numbers $s_i,x_i$ algebraically independent. This is possible by the Baire category theorem applied to the zero sets of the countably many nonzero rational polynomials. Put
\[
 \lambda_i=|u_i|_2,\quad n_i=u_i/\lambda_i,\qquad
 \mu_i=|u_{i-1}-u_i|_2,\quad a_i=(u_{i-1}-u_i)/\mu_i .
\]
Then \eqref{eq:balance} holds. There are positive lengths $L_i$ with $\sum_iL_i n_i=0$. Indeed, at the regular polygon all lengths are one, and after a small change one can solve for two lengths corresponding to nonparallel directions while leaving the rest equal to one.

Let $y_i$ denote the slope of $a_i$. The identities
\begin{equation}\label{eq:slopes}
 \frac{s_i}{s_{i-1}}=\frac{y_i-x_{i-1}}{y_i-x_i},
 \qquad
 \prod_i(y_i-x_{i-1})=\prod_i(y_i-x_i)
\end{equation}
hold with nonzero factors since consecutive $n_i$ are nonparallel. The field of all slopes together with $s_r$ recovers all $s_i,x_i$. Thus the slopes have transcendence degree at least $2r-1$. Each missing slope is a rational function of the others. Indeed, the product identity is linear in that slope. For a missing $x_i$ the only two factors involving it are $y_{i+1}-x_i$ on the left and $y_i-x_i$ on the right. If the linear coefficient vanished, the two products of remaining factors would be equal and nonzero, forcing $y_i=y_{i+1}$. For a missing $y_i$ the same argument forces $x_{i-1}=x_i$. Both are excluded in our neighborhood, since each pair turns through $2\pi/r$ at the regular polygon. Hence every $2r-1$ slopes are algebraically independent. In particular, distinct labels are nonparallel.

\lead{The active rows}
Take the norm given by the maximum of the absolute values of $n_i,a_i$. Choose $P_i-P_{i+1}=L_i n_i$ around a cycle of lengths $L_i$. Attach a unit leaf at each $i$ with value $P_i-a_i$. Since the forms are distinct unit directions up to sign, the only active rows are
\[
 n_i(U_i-U_{i+1})\le0,\qquad a_i(U_i)\le0 .
\]
Their weighted sum is zero by \eqref{eq:balance}. The $2r$ equations in $2r$ variables therefore have a nonzero kernel. In the kernel $U_i\in\ker a_i$, and $U_i$ determines $U_{i+1}$ uniquely because $n_i$ is nonzero on $\ker a_{i+1}$. The kernel has dimension one and every component of its generator is nonzero. Apply \eqref{eq:perturb} with $\phi=a_1$, $h=a_1$.

\lead{Smaller graphs}
For $k<r$ free vertices an independent row family uses at most $2k$ labels. For small perturbations divide each row by the first coordinate of its form. Its entries are now zeros, signed ones and signed slopes. A nonzero maximal row minor at any such perturbation gives a nonzero polynomial with rational coefficients in the slopes used, with one variable per label even when a label repeats. It remains nonzero at the limit by algebraic independence. This proves stability and completes the proof of Lemma~\ref{lem:block}.\hfill$\square$

\section{From scalar inequalities to exact testing numbers}\label{s:assemble}

\subsection{A fixed sequence of tests}

Fix finite $r$ and use Lemma~\ref{lem:block}. We specify $W_r$ by a countable list of rows. A row has a finitely supported probability vector $w$ on $\N$, a sign $\sigma$, and a threshold $\beta$ for each copy of the variable leaf. Choose a sequence listing each labeled row infinitely often, with weights $w_n$ and signs $\sigma_n$. Take $\epsilon_n\downarrow0$ positive and sufficiently small. In \eqref{eq:W} use the limiting norm for $E_0$ and the norm at $(\epsilon_n,\sigma_n)$ for $E_n$. Thus once the perturbation sizes are fixed, the space uses only the weights and signs. The thresholds enter the boundary data alone.

At every principal coordinate prescribe the limiting leaf values and in auxiliary coordinate $n$ prescribe the values at $(\epsilon_n,\sigma_n)$ with the corresponding thresholds. A given leaf uses the same threshold at every repetition of a row. The $O(\epsilon_n)$ estimate puts these boundary values in $W_r$. The variable leaf depends continuously and affinely on its table of thresholds in the product box $\prod_{\rm rows}[-\eta,\eta]$. Indeed, finitely many initial coordinates are continuous, and the tail variations are uniformly $O(\sup_{n>N}\epsilon_n)$. Its range is therefore compact.

Suppose first that at least one copy and all fixed leaves are prescribed. Every feasible extension has principal free assignments $P+t_jV$ with $(t_j)$ convergent by $\ell(V_1)=1$. For every row and each prescribed copy it satisfies
\begin{equation}\label{eq:table}
                         \sigma\sum_jw_jt_j\le\beta .
\end{equation}
In fact, along the repetitions of this row the first auxiliary free value tends to $P_1+(\sum_jw_jt_j)V_1$ by \eqref{eq:W}. Now use \eqref{eq:signal}. The division by $\epsilon_n$ in the finite-dimensional argument took place \emph{before} this limit.

Conversely, given a convergent solution of \eqref{eq:table} with $|t_j|\le\eta$, use $P+t_jV$ and take
\[
             P+\left(\sum_jw_{nj}t_j\right)V+R_n
\]
at coordinate $n$, with the correction of Lemma~\ref{lem:block}. These assignments are feasible and belong to $W_r$, as $R_n\to0$. For fixed tables the corrections are independent of $t=(t_j)$. The choice is affine and continuous in the \emph{supremum norm} on $c(\R)$. In fact two inputs $t,t'$ change the principal and auxiliary values at vertex $i$ by at most $\sup_{n\ge0}\|V_i\|_n\|t-t'\|_\infty$, since each $T_n$ is an average. A released leaf can always be assigned the value at its neighbor.

\lead{The list of rows}
Let $e_j$ denote a unit mass. Use the following four groups. Where both signs occur they count as separate rows.
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=1.65em]
\item For each $j$ take $w=e_j$, both signs and threshold $\eta$.
\item For each $j$ take $w=(e_{2j-1}+e_{2j})/2$, both signs and threshold zero.
\item For each finitely supported rational $v$ with $\|v\|_1=1$, take $\sigma=1$,
$w_{2j-1}=\max(v_j,0)$, $w_{2j}=\max(-v_j,0)$ and threshold $\eta b_v$, $|b_v|\le1$.
\item Reserve a separate row for each $i$ and each sign, with $w=e_{4i-3}$. Initially use threshold $\eta$. Section~\ref{s:aff} will vary these thresholds.
\end{enumerate}
The first two groups and convergence imply
\begin{equation}\label{eq:pairs}
               t_{2j-1}=\eta u_j,\qquad t_{2j}=-\eta u_j,\qquad u\in B_{c_0},
\end{equation}
since the common limit must be zero. The third imposes $\langle v,u\rangle\le b_v$. For a nonempty closed convex $K\subseteq B_{c_0}$ put $b_v=\sup_{u\in K}\langle v,u\rangle$. The resulting constraints describe $K$ exactly by Hahn--Banach separation and density of the rational directions in the unit sphere of $\ell_1$. The support function is Lipschitz there because $K$ is bounded. For $K=\varnothing$ take every $b_v=-1$, using opposite directions to get a contradiction.

Even for inconsistent tables, each principal problem separately admits $P$ and each auxiliary problem separately allows the choice $t=-\sigma_n\eta$ with its correction. Thus Lemma~\ref{lem:W} gives $L_{W_r}(f)\le1$ for every table in the box. This statement applies to simultaneous copies as well.

\lead{Two incompatible inequalities}
With one variable leaf, take $b_{e_1}=b_{-e_1}=-1$ in group 3 and set all other $b_v=1$. Feasibility would force both $u_1\le-1$ and $u_1\ge1$. Each auxiliary problem still has its own solution. What fails is the existence of one convergent principal sequence compatible with all these solutions. The full infimum is exactly one, since a smaller infimum would imply feasibility at one.

\subsection{Keeping the dual fixed}

For fixed $d$, let $U$ be the $c_0$-sum of countably many copies of each of the following blocks:
\[
 \R,\quad \ellp,\quad \ell_2^d,\quad
 \text{all } E_0,E_n\text{ used for }W_r,\quad r\in I_d,\ r<\infty .
\]
Here a $c_0$-sum has supremum norm and coordinate norms tending to zero. All block dimensions are at most $d$. A normalized Auerbach basis and its biorthogonal functionals identify each block with a coordinate space in the maximum norm with distortion at most $d$. For example, maximize the absolute determinant of basis vectors in the unit ball. Replacing one vector shows that each coordinate functional has norm at most one. Thus $U$ is isomorphic to $c_0$. Set
\begin{equation}\label{eq:Y}
                 Y_\infty=U,\qquad Y_r=U\oplus_\infty W_r\quad(r<\infty).
\end{equation}
All are isomorphic to $c_0$. By Lemma~\ref{lem:W} their duals are linearly isometric by reindexing the $\ell_1$-sums, since every block already occurs infinitely many times.

In $U$ every problem has an optimal extension. Solve separately in each block. Assigning zero at free vertices gives upper bounds on the coordinate optima tending to zero. On components with a prescribed vertex, path estimates now force the minimizing assignments to tend to zero too. On the other components choose zero. Consequently the infimum is the supremum of the coordinate infima. Lemma~\ref{lem:helly}, with the same upper-bound proof in dimension one, gives the upper bound $(d-1)q+2$ by interchanging the supremum with a finite maximum. The Euclidean $d$-block gives equality by contractive projection. Proposition~\ref{prop:dual} now gives this infimal testing number for all $Y_r$. Lemmas~\ref{lem:error} and~\ref{lem:block} give attainment for $Y_r$ on every graph with fewer than $r$ free vertices by solving in both summands.

\subsection{Realizing intersections}

\begin{theorem}\label{th:many}
For finite $r\in I_d$ and any $M\ge1$ there is a connected graph with $r$ free vertices, a fixed background of prescribed leaves and $M$ further leaves. One can prescribe the latter independently from closed convex sets $K_1,\ldots,K_M\subseteq B_{c_0}$, including empty sets. For every $I\subseteq\{1,\ldots,M\}$, retaining the background and precisely those further values indexed by $I$ gives feasibility at one exactly when
\[
                        \bigcap_{i\in I}K_i\ne\varnothing ,
\]
where the empty intersection is $B_{c_0}$. A fixed continuous linear map sends the feasible extensions onto the intersection and admits a continuous affine right inverse there when it is nonempty. All boundary distances equal graph distances, and every test on at least two values has infimum one.
\end{theorem}
\begin{proof}
Use the graph of Lemma~\ref{lem:block} with $M+1$ copies. Keep one copy encoding $B_{c_0}$ in the background so that \eqref{eq:pairs} applies even for $I=\varnothing$. Use the table for $K_i$ on copy $i$. On the $W_r$ component of any assignment $F\in Y_r^V$ take the principal values $X_j$ at free vertex $1$. The map
\[
                     \Pi(F)_j=\frac{\ell(X_{2j-1}-X_{2j})}{2\eta}
\]
always has values in $c_0$. Equations \eqref{eq:table}--\eqref{eq:pairs} give exactly the stated range. For $u$ in the intersection, \eqref{eq:pairs} followed by the assignments after \eqref{eq:table} gives a continuous affine right inverse in $W_r$. Released leaves are placed at their neighbor in this component.

In the scalar blocks of $U$ use the fixed map
\begin{equation}\label{eq:metric}
                      v\longmapsto (d_H(v,b))_{b\in B}
\end{equation}
on every vertex, with $B$ the original full boundary. Put zero in unused blocks. This assignment has stretch at most one and realizes every boundary distance. The $W_r$ component has infimum at most one, so its boundary distances are at most the graph distances by approximation. Thus the full infimum is at most one and any two retained values force it to be at least one. The fixed assignment \eqref{eq:metric} also completes the right inverse for every $I$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
It remains to force failure at $r$ with arbitrarily many required boundary values. For any $M\ge2$, in $B_{c_0}$ take the $M$ sets defined separately by
\[
         u_j\le0\quad(1\le j<M),\qquad \sum_{j=1}^{M-1}u_j\ge1 .
\]
The intersection is empty. Omitting the last inequality permits zero, and omitting the $j$th permits $e_j$. Theorem~\ref{th:many} gives infimum one without attainment. Every test of size less than $M$ succeeds, since it omits a variable value and one may first keep all background values. This proves $a_{Y_r}=r$ and $h_{Y_r}(q)=\infty$ for $q\ge r$. The remaining cases follow from the calculation for \eqref{eq:Y} and equality of the testing numbers below $a_{Y_r}$.
\end{proof}

\lead{Larger block dimensions}
The same proof works for every integer $d>3$ with $I_d=I_3$. In \eqref{eq:Y} keep the same $W_r$ and include $\ell_2^d$ in $U$. All the other blocks have dimension at most three. The sharp infimal number is therefore $(d-1)q+2$, with precisely the same attainment thresholds and exact testing rule as in \eqref{eq:main}.

\section{The sets seen by one moving leaf}\label{s:aff}

We prove Theorem~\ref{th:aff} using just one variable leaf, with no extra copy. The last group of rows will require the odd coordinates of $u$ in \eqref{eq:pairs} to equal the image of the parameter. The even coordinates will describe a probability measure.

\subsection{Necessary conditions}

For any fixed translation in $Y_r$ and bounded linear map $E\to Y_r$, the relation between $x\in E$ and feasible free assignments in $Y_r^r$ is closed and convex. Its projection is analytic because both spaces are Polish. Suppose this projection $C$ lies in $B_E$, and let $\nu$ be a Borel probability concentrated on $C$. By the Jankov--von Neumann selection theorem and universal measurability of analytic sets \cite[Theorems 18.1 and 21.10]{kech}, the assignments can be chosen measurably on $C$ for the completion of $\nu$. A path from each vertex to a fixed prescribed leaf bounds all selected values uniformly. They are Bochner integrable by separability. On each edge the norm of the integral of the difference is at most the integral of its norm. Thus the averaged assignment is feasible at $x=\int x'\,d\nu(x')$. This proves necessity.

This condition agrees here with the usual notion of a barycentric set \cite[Section 3]{banakh}. A probability concentrated on $C$ in the sense of the completion has a Borel subset of $C$ of full measure. By inner regularity it therefore restricts to a Radon probability on $C$. Conversely any Radon probability on $C$ pushes forward to one concentrated on $C$ in $E$, by compact approximation.

In finite dimensions closure under barycenters is equivalent to convexity. Two-point measures give one implication. For the other, the barycenter $b$ belongs to $\overline C$ by separation. In the relative interior of $\overline C$, take a small simplex containing $b$ in its relative interior and perturb its vertices into $C$ while retaining $b$ inside. At a relative boundary point a supporting hyperplane through $b$ has nonnegative slack of integral zero. The measure is concentrated on $C$ in that hyperplane, so induction on the affine dimension applies, starting with dimension zero.

In $c_0$ the finitely supported nonnegative probability vectors form a convex countable union of compact simplices. The probability giving mass $2^{-j}$ to $e_j$ has barycenter $(2^{-j})_{j\ge1}$ outside this set. Hence even a Borel convex set may fail the necessary condition.

\subsection{A closed convex set of probability codes}

Fix functionals $\phi_i\in B_{E^*}$ separating points of $E$, for instance norming functionals at a countable dense subset of the unit sphere. For the zero space use zero functionals. Define the compact injection
\[
               T:E\to c_0,\qquad (Tx)_i=2^{-i}\phi_i(x) .
\]
It is a norm limit of finite-rank truncations. For $a,b\in c_0$ let $a\oplus b$ denote their interleaving, with $a$ in the odd positions.

\begin{lemma}\label{lem:code}
If $C\subseteq B_E$ is analytic and closed under barycenters, there is a closed convex $K_C\subseteq B_{c_0}$ such that
\[
              \{a:\text{some }b\text{ satisfies }a\oplus b\in K_C\}=T(C).
\]
\end{lemma}
\begin{proof}
Use the empty set if $C$ is empty. Otherwise let $f:\BB\to C$ be a continuous surjection from Baire space $\BB=\N_0^{\N}$, where $\N_0=\{0,1,\ldots\}$ \cite[Section 14]{kech}. Write $[s]$ for the cylinder of a finite string $s$, and $sj$ for the string with digit $j$ appended. For a Borel probability $p$ on $\BB$ enumerate the following coordinates in a fixed order as $b(p)$:
\begin{equation}\label{eq:code}
     m_s=2^{-|s|}p([s]),\qquad
     v_{s,k}=2^{-|s|}\sum_{j\ge k}p([sj]),\qquad k\in\N_0 .
\end{equation}
All are in $[0,1]$ and form a null sequence. For any positive cutoff only finitely many levels can contribute. At one level the total mass is one, so only finitely many strings can contribute, and for each such string the tails tend to zero.

The codes form a closed convex subset of $c_0$. Indeed they are described there by nonnegativity and the affine equalities
\[
              m_\varnothing=1,\qquad v_{s,0}=m_s,\qquad
              v_{s,k}=v_{s,k+1}+2m_{sk}.
\]
Telescoping and $v_{s,k}\to0$ ensure that the recovered cylinder masses $2^{|s|}m_s$ are consistent. They define a unique probability by the extension theorem for countable products. The tail coordinates prevent mass from escaping through unbounded digits.

Now take
\[
       K_C=\left\{T\left(\int f\,dp\right)\oplus b(p):
                    p\text{ a Borel probability on }\BB\right\}.
\]
Both the code and integration are affine in $p$, so $K_C$ is convex. The bounds on $f$, $T$ and the code put it in $B_{c_0}$. If a sequence of its elements converges in $c_0$, the codes converge to the code of a probability $p$, with convergence of each cylinder mass. This implies weak convergence of the probabilities. Indeed each open set is a countable disjoint union of cylinders, so finite subsums give the open-set lower bound in the Portmanteau theorem. Each $\phi_i\circ f$ is bounded continuous. Consequently every odd coordinate of the limit agrees with $T(\int f\,dp)$, proving closedness. Closure under barycenters gives inclusion of the projection in $T(C)$ by pushing $p$ forward under $f$. Point masses give the reverse inclusion.
\end{proof}

\subsection{One affine direction for all the sets}

\begin{proof}[Completion of the proof of Theorem~\ref{th:aff}]
Use the graph of Lemma~\ref{lem:block} with one variable leaf. In its table use $K_C$ from Lemma~\ref{lem:code} in group 3. In group 4, for index $i$ and sign $\sigma$, set
\begin{equation}\label{eq:link}
                         \beta=\eta\sigma(Tx)_i .
\end{equation}
For $x\in B_E$ all thresholds are in the box. In group 4 the two signs of \eqref{eq:table} require $u_{2i-1}=(Tx)_i$ because $t_{4i-3}=\eta u_{2i-1}$. Thus a feasible extension exists exactly when $Tx\in T(C)$, equivalently $x\in C$. As in \eqref{eq:metric}, use the same scalar distance coordinates throughout. They give the asserted distances and infima.

The boundary value on the moving leaf has the form $y_C+J_Ex$. Its linear part is independent of $C$ because group 4 uses its own rows. It has zero principal coordinates and auxiliary coefficients bounded in norm by a constant times $\epsilon_n$ on $B_E$. Hence it defines a compact operator by finite truncation. Every $i$ occurs with a nonzero coefficient, so this map is injective. At $x=0$ the compactness of the table image gives a common compact set of translations. For $x$ outside $B_E$ the affine formula still defines an element of $Y_r$ since its thresholds are bounded for each fixed $x$. The necessary part of \eqref{eq:signal} holds at arbitrary thresholds. Groups 1--3 still force $u\in K_C$, and the two signs in group 4 still give $u_{2i-1}=(Tx)_i$. This would force $Tx\in T(C)$ and hence $x\in C$, a contradiction. This proves \eqref{eq:slice} on all of $E$.

For the isometric option choose the sequence $\epsilon_n$ from the start small enough that the linear part above has norm at most one. This works uniformly since $\|T\|\le1$. For $E=c_0$ or $\ellp$ include an isometric copy of $x$ on the moving leaf in unused blocks of $U$, with zero there on all other vertices. The corresponding edge has length one. This preserves feasibility and the infimal upper bound throughout $B_E$, and the necessary conditions in $W_r$ are unchanged. The resulting map $J_E$ is isometric.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:circle}]
The open Euclidean disk together with any analytic $D_0\subseteq S^1$ is analytic and convex, since every open chord with distinct endpoints in the closed disk lies in its interior. Apply Theorem~\ref{th:aff} with the planar isometry. For $r=1$ the graph is exactly the three-leaf star with unit lengths. Its free value is a common point of the three balls if and only if the prescribed data are feasible at one.
\end{proof}

\begin{corollary}\label{cor:complete}
For each finite $r\in I_d$ there exist a graph with $r$ free vertices, prescribed data off one boundary leaf and a compact circle $P\subset Y_r$ of values for that leaf such that $\cA_r\cap P$ is complete analytic in $P$ under continuous reductions from zero-dimensional Polish spaces. For every graph with fewer than $r$ free vertices and fixed lengths, the set of boundary maps feasible at one in $Y_r$ is closed.
\end{corollary}
\begin{proof}
Let $\mathcal T$ be the compact space of trees on $\N_0$ and $\mathrm{IF}$ its complete analytic subset of trees with an infinite branch \cite[Theorem 27.1]{kech}. Trees are coded by their indicators on a countable set of finite strings, so $\mathcal T$ embeds continuously into a Cantor subset of the circle. Choose such an embedding, and use the image of $\mathrm{IF}$ as $D_0$ in the disk construction just given, now with any finite $r$. The corresponding translated isometric circle is compact. The embedding followed by this parametrization is a continuous map whose preimage of the feasible set is exactly $\mathrm{IF}$. It reduces $\mathrm{IF}$ to feasibility. Analyticity was proved above. In particular the resulting set is non-Borel. Below the threshold, feasibility is equivalent to $L_Y(f)\le1$. Changing boundary values by at most $\delta$ changes the infimum by at most $2\delta/\min_e l_e$, by keeping all free values fixed. The edgeless case is immediate.
\end{proof}

\subsection{Comparison with nearest-point theory}\label{ss:kauf}
Kaufman \cite{kauf} characterized, up to renorming, the sets of points having a nearest point in a fixed closed nonreflexive subspace of a separable Banach space. We give a reduction to isolate the part of Corollary~\ref{cor:circle} obtainable from that theorem alone.

Take a Cantor set $K$ in an open semicircle of $S^1$ and an analytic set $A\subseteq K\times S^1$ whose sections $A_k$ run through all analytic subsets of $S^1$. To construct it, identify $K$ with the space of bit sequences and use the bits of $k$ to select a union of basic open sets in $S^1\times\N_0^\N$, where $\N_0=\{0,1,\ldots\}$ and $\N=\{1,2,\ldots\}$. Membership in this union is open jointly in all variables. Complement and project away the last variable. This gives the desired set since the closed sections before projection exhaust all closed sets \cite[Section 14]{kech}.

Let $Q:X=c_0\to\R^4$ take the first four coordinates and $Z=\ker Q$. The subspace $Z$ is isomorphic to $c_0$, hence nonreflexive. The preimage under $Q$ of the union of the lines spanned by $(k,x)$ for $(k,x)\in A$ is analytic, contains $Z$, and is invariant under adding $Z$ and under nonzero scalings. By \cite[pp.~1157--1158]{kauf} an equivalent norm on $X$ makes this exactly the set of points having a nearest point in $Z$. Kaufman's construction allows a prescribed locally uniformly rotund quotient norm, so take the Euclidean norm. Let $R$ be a linear section of $Q$ and $z_{k,x}=R(k,x)/\sqrt2$. For $k\in K$ and $x\in S^1$ these lifts have distance one from $Z$. No two parameter pairs span the same line, since $K$ contains no antipodal pair.

Choose $M>1+\|R\|$ and on $X\oplus\R^2$ use
\[
 N(z,u,v)=\max\{|u|+|v|,\ |u|+|Qz|_2,\ |v|+\|z\|/M\}.
\]
The unit balls at $(0,\pm1,0)$ meet in the set of $(z,0,0)$ with $z\in Z$, $\|z\|\le M$. The ball at $(z_{k,x},0,1-1/M)$ meets this set exactly when $\|z_{k,x}-z\|\le1$ for some such $z$, equivalently $x\in A_k$. To check the cutoff, let $z_j\in Z$ satisfy $\|z_{k,x}-z_j\|\to1$. Then $\|z_j\|\le\|R\|+1+o(1)<M$ eventually. Thus $(z_j,0,0)$ gives approximations with maximal distance tending to one. All three center distances are two. For either mixed pair, the second term of $N$ equals two, and the first and third are at most two by $\|z_{k,x}\|\le\|R\|$. Finally, add a Euclidean plane by a maximum direct sum, putting $x$ in this block at the moving center and zero at the other centers. This preserves the conclusions and makes the direction isometric since $N(R(0,x)/\sqrt2,0,0)\le |x|_2$. Thus the circle example has a direct antecedent in approximation theory. Our construction gives the full classification \eqref{eq:slice} at each finite threshold while imposing \eqref{eq:main} within a common dual isometry class.

\section{A target for which the obstruction is a cycle}\label{s:forest}

The first failure can also be described by the shape of the graph. Fix $Y^\circ=Y_3$ in the family $d=2$. For a finite simple graph $G$, consider all problems in which $G$ is precisely the subgraph induced by the free vertices. Edge lengths are arbitrary positive numbers, and one may add any finite boundary with arbitrary incident edges and prescribed values.

\begin{theorem}\label{th:forest}
For $Y^\circ$ the following conditions on $G$ are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $G$ is a forest.
\item Every such problem attains its infimum.
\item Some finite exact test size works for all such problems.
\end{enumerate}
The sharp uniform exact test size over forests with at most $q$ free vertices is $q+2$ for $q\ge1$. If $G$ contains a cycle, feasibility with one moving boundary value can be complete analytic on a compact set.
\end{theorem}
\begin{proof}
For a forest, take any subfamily of the rows \eqref{eq:rows} in the planar construction of Section~\ref{ss:cycle}. We show that the kernel dimension depends only on label equalities and their positions. Distinct labels are nonparallel in the limit and for small perturbations. If an internal edge has two different labels then its endpoints have equal unknowns in the homogeneous system. Contract all such edges. This preserves kernel dimension. Delete duplicate constraints, disregard signs, and remove edges with no row. The remaining graph is a forest with one label per remaining edge and possibly several constraints on individual vertices.

Root each tree. In the subtree below $v$, including $v$, let $S_v$ be the space of possible values of $U_v$ and $k_v$ the dimension of a fiber after fixing any such value. Inductively $S_v$ is the plane, zero or the kernel of a label. Indeed a child $w$ joined by label $\phi$ requires $\phi(U_v)\in\phi(S_w)$. This image is zero exactly if $S_w=0$ or $S_w=\ker\phi$, and is otherwise the whole line. Intersect the resulting kernels at $v$ with the original constraints there. This proves the description, starting at the leaves. The fiber dimension is
\[
             k_v=\sum_{w\text{ child of }v}
             (k_w+\dim S_w-\dim\phi_{vw}(S_w)).
\]
The sum at a leaf is zero. The kernel dimension for a tree is $k_v+\dim S_v$ at its root. It is independent of the angles, proving stability. Lemma~\ref{lem:error} and the attainment property of $U$ give (ii). For (iii) the infimal tests give a bound of one on the full infimum whenever the corresponding exact tests pass. Only the original problem needs to attain its infimum, so it causes no problem if release of boundary vertices creates a cycle among the new unknowns. The lower bound over forests comes from Lemma~\ref{lem:helly} in the Euclidean plane block of $U$, using the norm-one projection onto it. When there are no free vertices, pairs suffice.

Conversely, choose three vertices on a simple cycle of $G$. Replace the three internal edges in the $r=3$ examples by the corresponding arcs, distributing each length in positive parts. Keep the boundary leaves at the chosen vertices. At any stretch bound, the triangle inequality along each arc gives the original edge constraint. Conversely, linear interpolation in proportion to the lengths fills each arc at the same bound. Set vertices off the cycle equal to the first chosen vertex and give every remaining edge of $G$, including chords, twice the total cycle length. Such edges impose no further restrictions because all cycle values are within the stretch bound times the cycle length of one another. This construction preserves feasibility at each bound for every boundary test, and hence preserves each infimum. Thus the examples in Theorem~\ref{th:many} used to prove \eqref{eq:main} violate both (ii) and (iii), and Corollary~\ref{cor:complete} carries over as well.
\end{proof}

The same elimination proves attainment on all free forests in the spaces $Y_r$ with $3\le r<\infty$ in either family. For those targets a cycle with at least $r$ vertices suffices for the converse construction, by using $r$ arcs in place of three. For example, the triangle alone cannot witness failure when $r>3$.

The quantifier over all data is essential. A cycle permits examples of nonattainment in $Y^\circ$, while constant boundary data always attain their optimum. The target matters too. In the family $d=3$ the example with $r=2$ already has a single edge between its free vertices.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\begingroup
\clearpage
\small
\setlength{\bibsep}{6pt}

\endgroup
\end{document}